\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\Ear}{E_{\mathrm{ar}}}
\newcommand{\Ean}{E_{\mathrm{an}}}
\newcommand{\Ehol}{E_{\mathrm{hol}}}
\newcommand{\wbar}{\bar w_H}
\newcommand{\rbar}{\bar r}

\makeatletter
\g@addto@macro\UrlBreaks{\do\_}
\makeatother
\DeclareUrlCommand\lean{\urlstyle{tt}}
\newcommand{\leancommit}{\texttt{7c53176}}

\begin{document}

\hypersetup{pdftitle={The base-b irrationality exponent of log r is one},pdfauthor={Shawn Krisman}}
\title[The base-$b$ irrationality exponent of $\log r$]{The base-$b$ irrationality exponent of the logarithm of a
rational number is one}

\author{Shawn Krisman}


\begin{abstract}
Let $r\ne1$ be a positive rational number and $b\ge2$ an integer. We prove that for every $\nu>1$ the inequality
$|\log r-p/b^n|\le b^{-n\nu}$ has only finitely many solutions $(n,p)\in\NN\times\ZZ$; that is, the base-$b$
irrationality exponent of $\log r$ equals $1$. More generally, if $x=y+v$, where $v$ is rational and $y\ne0$ is a
rational linear combination of logarithms of positive rational numbers, then $|x-p/q|>q^{-1-\varepsilon}$ for all large
integers $q$ whose prime factors lie in a fixed finite set. This is the analogue for logarithms of Ridout's theorem
on algebraic numbers. Consequences: the greatest prime factor of the denominators of the continued-fraction
convergents of $x$ tends to infinity, and the base-$b$ expansion of $x$ has no constant block of digits
$d_{n+1},\dots,d_{\lfloor(1+\varepsilon)n\rfloor}$ for large $n$, so the number of digit changes up to position $N$
grows faster than $\log N$. The proof combines Yu's common-base divisibility argument for $\pi$ with the
moving-centre interpolation theorem of Liu, Jiang and Zhang. The new step is a row decomposition of the
interpolation matrix in which the powers of $r$ are absorbed into integer vectors. All results are formally verified
in Lean~4 with Mathlib, including the interpolation theorem; the formal proof uses only the standard axioms.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a real number $y$ let $\|y\|$ be its distance to the nearest integer. For an integer $b\ge2$, the base-$b$
irrationality exponent $\mu_b(x)$ of a real number $x$ is the supremum of the real numbers $\nu$ for which the
inequality
\[
\Bigl|x-\frac p{b^n}\Bigr|\le b^{-n\nu}
\]
has a solution $p\in\ZZ$ for infinitely many $n\in\NN$. Thus $\mu_b(x)=1+\limsup_n(-\log\|b^nx\|)/(n\log b)$ for irrational $x$. This is the exponent introduced by
Rivoal \cite{Riv08}; in the notation of Amou and Bugeaud \cite{AB10} and Bugeaud \cite[Ch.~7]{Bug12} the limsup is
$v_b(x)$. Rounding gives $\mu_b(x)\ge1$ for every $x$, and $\mu_b(x)\le\mu(x)$, where $\mu(x)$ is the usual
irrationality exponent. For algebraic irrational $x$, Ridout's theorem \cite{Rid57} gives $\mu_b(x)=1$, and
more generally $|x-p/q|>q^{-1-\varepsilon}$ for all large $q$ whose prime factors lie in a fixed finite set. Yu
\cite{Yu} recently proved $\mu_b(\pi)=1$ for every $b\ge2$, together with the analogous bound for $\pi$ with
smooth denominators.

In this paper $\log$ is the natural logarithm, $\NN=\{0,1,2,\dots\}$, and a positive integer $q$ is
\emph{$S$-smooth}, for a finite set $S$ of primes, if all prime factors of $q$ lie in $S$.

\begin{theorem}\label{thm:A}
Let $r\ne1$ be a positive rational number, let $b\ge2$ be an integer and let $\nu>1$. Then there are only finitely
many pairs $(n,p)\in\NN\times\ZZ$ with
\begin{equation}\label{eq:A}
\Bigl|\log r-\frac p{b^n}\Bigr|\le b^{-n\nu}.
\end{equation}
In particular $\mu_b(\log r)=1$.
\end{theorem}

No coprimality condition is imposed: $p$ need not be prime to $b$, and $b$ may share prime factors with the
numerator or denominator of $r$.

\begin{theorem}\label{thm:B}
Let $x=u\log s+v$ with $s\in\QQ_{>0}\setminus\{1\}$, $u\in\QQ\setminus\{0\}$ and $v\in\QQ$. Let $S$ be a finite set of
primes and $\varepsilon>0$. Then
\[
\Bigl|x-\frac pq\Bigr|>q^{-1-\varepsilon}
\]
for all $p\in\ZZ$ and all sufficiently large $S$-smooth integers $q$. Every real number of the form
$\sum_kc_k\log s_k+v$ (a finite sum) with $c_k,v\in\QQ$, $s_k\in\QQ_{>0}$ and $\sum_kc_k\log s_k\ne0$ is of the form
$u\log s+v$ above. In particular, $\mu_b(x)=1$ for every such $x$ and every integer $b\ge2$.
\end{theorem}

Irrationality of these numbers is classical (it follows from the Hermite--Lindemann theorem); the content of
Theorem~\ref{thm:B} is the exponent. Let $P(q)$ be the greatest prime factor of an integer $q\ge2$.

\begin{corollary}\label{cor:C}
Let $x$ be as in Theorem~\ref{thm:B}, let $\delta>0$, and let $p_k/q_k$ be rational numbers with $q_k\to\infty$ and
$|x-p_k/q_k|\le q_k^{-1-\delta}$ for all large $k$. Then $P(q_k)\to\infty$. In particular, the greatest prime factor
of the denominator of the $k$-th continued-fraction convergent of $x$ tends to infinity with $k$.
\end{corollary}

For $x$ real and $b\ge2$ write $x=d_0+\sum_{k\ge1}d_kb^{-k}$ with $d_0=\lfloor x\rfloor$ and
$d_k\in\{0,\dots,b-1\}$ (the expansion is unique for irrational $x$), and let
$C_b(N)=\#\{1\le k\le N:d_k\ne d_{k+1}\}$ be the number of digit changes.

\begin{corollary}\label{cor:D}
Let $x$ be as in Theorem~\ref{thm:B} and let $b\ge2$.
\begin{enumerate}
\item[(a)] Let $\varepsilon>0$. For all sufficiently large $n$, the base-$b$ digits $d_k$ of $x$ with
$n<k\le(1+\varepsilon)n$ are not all equal.
\item[(b)] $C_b(N)/\log N\to\infty$ as $N\to\infty$. Consequently, for every digit $d$,
$\#\{1\le k\le N:d_k\ne d\}/\log N\to\infty$. In base $2$, the number of zeros and the number of ones among the
first $N$ binary digits of $x$ both exceed every constant multiple of $\log N$ for large $N$.
\end{enumerate}
\end{corollary}

For example, the binary expansions of $\log2$, $\log3$ and $\log(3/2)$ have no constant block of length $\varepsilon n$
starting at position $n$, for any fixed $\varepsilon>0$ and all large $n$. None of these results is effective: the proof
gives no bound for the threshold in Theorem~\ref{thm:A}.

\subsection*{Context}
The best bound for $\mu(\log2)$ obtained by classical methods is $\mu(\log2)\le3.57455\ldots$, due to Marcovecchio
\cite{Mar09}. In 2026 OpenAI \cite{OAI} proved $\mu(\pi)=2$ by a separated-weight interpolation theorem combined with
Laurent's interpolation determinants \cite{Lau91}, and Liu, Jiang and Zhang \cite{LJZ} extended the
interpolation theorem to moving centres and proved $\mu(\log r)=2$ for every positive rational $r\ne1$. These give
$\mu_b(\pi)\le2$ and $\mu_b(\log r)\le2$. The bound for general denominators cannot go below $2$, by Dirichlet's
theorem. Yu \cite{Yu} showed that for denominators $b^n$ the arithmetic side of the OpenAI determinant gains a
large power of $b$, and proved $\mu_b(\pi)=1$. Chudnovsky \cite{Chu30820} proved the analogue of $\mu=2$ for linear
forms in several logarithms of rational numbers. Combined with $\mu(\log r)=2$, a theorem of Adamczewski
\cite{Ada10}, which generalises Ferenczi and Mauduit \cite{FM97}, gives a lower bound for the subword complexity of
the base-$b$ expansion of $\log r$; Corollary~\ref{cor:D} concerns a different statistic, the lengths of constant
blocks. Ridout-type bounds with smooth denominators, as in Theorem~\ref{thm:B}, do not follow from $\mu=2$.

The references \cite{OAI,LJZ,Yu,Chu30820} are recent preprints that have not been peer-reviewed; \cite{OAI,LJZ,Yu}
state that their proofs were produced with substantial help from AI systems. The proofs of \cite{OAI,Yu,Chu30820}
come with Lean formalisations; \cite{LJZ} states that its proof was checked in Lean but links no code, and an
independent Lean proof of $\mu(\log r)=2$, also AI-generated, is \cite{RLog}. We say below exactly what we use from
these sources and how it is checked.

\subsection*{The method and what is new}
The proof of Theorem~\ref{thm:A} is Yu's argument \cite{Yu} with the interpolation theorem of OpenAI \cite[Thm.~2.1]{OAI},
in which the multiplicative coordinate is $Y=1+t$ at every centre, replaced by the moving-centre interpolation theorem
of Liu, Jiang and Zhang \cite[Cor.~4]{LJZ}, in which it is $Y=y_j(1+t)$ with pairwise distinct $y_j\ne0$. We take
$y_j=r^j$. Assume \eqref{eq:A} has infinitely many solutions, pick $m$ of them, $p_i/q_i$ with $q_i=b^{n_i}$, and form
the interpolation matrix $\cM_H$ with entries
\[
[t^su^\beta]\,r^{jh}(1+t)^h\prod_{i=1}^m\Bigl(j\frac{p_i}{q_i}+G_i(t)+u_i\Bigr)^{\alpha_i},
\]
where $G_i$ is a truncation of $\log(1+t)$. The interpolation theorem gives a nonzero maximal minor $\Delta_H$
for arbitrarily large $H$. An analytic argument bounds $|\Delta_H|$ from above (Section~\ref{sec:analytic}), and an
arithmetic argument bounds it from below (Section~\ref{sec:arith}). For general denominators the two bounds
contradict each other only when $\nu>2$. Yu's observation is that when all $q_i$ are powers of one integer $b$, every row of
the rescaled matrix is a combination of a fixed family of integer vectors with coefficients divisible by large
powers of $b$; a multilinear argument then shows that $\det\cM_H$ is divisible by a large power of $b$, and this
improves the arithmetic bound enough to reach every $\nu>1$.

The new step is Lemma~\ref{lem:rowdec}: Yu's row decomposition survives the twist by $r^{jh}$. Liu, Jiang and Zhang
clear the powers of $r=r_1/r_2$ by multiplying column $(h,\alpha)$ by $r_2^{(K-1)h}$ \cite[Lemma~7 and (19)]{LJZ}, which
turns $r^{jh}$ into $r_1^{jh}r_2^{(K-1-j)h}$, at the cost $(K-1)\log r_2/w_0$ per unit of $MH$ \cite[(18)]{LJZ}. The
point is that this factor depends only on the row block $j$ and the column, so it can be absorbed into the integer
vectors of Yu's decomposition, while Yu's coefficients and their powers of $b$ are unchanged; and the cost tends to
zero in Yu's choice of parameters. The rest is routine: Yu's parameter regime is compatible with the hypotheses of
the moving-centre interpolation theorem (Remark~\ref{rem:regime}), and the analytic bound, which Yu already proves
for every $\nu>0$ \cite[Prop.~2.3]{Yu}, carries over to the logarithmic setting (Proposition~\ref{prop:analytic}). The
corollaries follow from Theorem~\ref{thm:A} by Yu's arguments \cite[\S5]{Yu}. Rivoal \cite{Riv08} showed that
$\mu_2(x)=1$ implies lower bounds for the bits-counting function of $x$; Corollary~\ref{cor:D}(b) is of this kind.

\subsection*{Status of the proof}
The text below is a complete proof of Theorems~\ref{thm:A} and~\ref{thm:B} and Corollaries~\ref{cor:C}
and~\ref{cor:D}, except for the interpolation theorem (Theorem~\ref{thm:interp}), which we quote from \cite{LJZ}.
Its proof in \cite{LJZ} follows \cite[\S2]{OAI} and has not been peer-reviewed. However, Theorem~\ref{thm:interp} is
proved in Lean, with the standard axioms only, in the library \cite{RLog}, and all the results stated above are
formally verified in Lean~4 with Mathlib, with the standard axioms only, on top of that library
(Section~\ref{sec:lean}). In this sense the results are unconditional: what one has to trust is the Lean kernel and
Mathlib, and the agreement of the formal statements with the statements above. The formal proof of the interpolation
theorem is kernel-checked but has not been read by a human expert. Section~\ref{sec:lean} lists the differences
between the formal proof and the text.

We searched for earlier proofs of these statements on arXiv, on the Hexagon preprint server (hexagonmath.org), on
GitHub and on Zenodo on 4~December~2026, and found none; we did not search MathSciNet.

\subsection*{Organisation}
Section~\ref{sec:setup} states the interpolation theorem and sets up the matrix. Section~\ref{sec:arith} contains
the twisted row decomposition and the arithmetic lower bound, Section~\ref{sec:analytic} the analytic upper bound,
and Section~\ref{sec:proof} the choice of parameters and the proof of Theorem~\ref{thm:A}. Section~\ref{sec:cor}
deduces Theorem~\ref{thm:B} and the corollaries. Section~\ref{sec:remarks} contains remarks and exact checks of
two steps, and Section~\ref{sec:lean} describes the formal verification.

\section{The interpolation theorem and the matrix}\label{sec:setup}

We use multi-index notation: for $\alpha,\beta\in\NN^m$ and $w\in\RR^m$, $w\cdot\alpha=\sum_iw_i\alpha_i$,
$|\alpha|=\sum_i\alpha_i$, $\beta\le\alpha$ means $\beta_i\le\alpha_i$ for all $i$, $X^\alpha=\prod_iX_i^{\alpha_i}$ and
$\binom\alpha\beta=\prod_i\binom{\alpha_i}{\beta_i}$. We use $0^0=1$.

\subsection{Moving-centre interpolation}
Let $m\ge1$. For positive rationals $W=(w_0,w_1,\dots,w_m)$ let $\cP_W(H)$ be the space of complex polynomials in
$Y,X_1,\dots,X_m$ spanned by the monomials $Y^hX^\alpha$ with $w_0h+w\cdot\alpha\le H$, where $w=(w_1,\dots,w_m)$.
For positive rationals $V=(v_0,v_1,\dots,v_m)$ let $\cJ_V(H)$ be the quotient of $\CC[[t,u_1,\dots,u_m]]$ by the
ideal of series all of whose monomials $t^su^\beta$ satisfy $v_0s+\sum_iv_i\beta_i\ge H$. The monomials $t^su^\beta$
with $v_0s+\sum_iv_i\beta_i<H$ form a basis of $\cJ_V(H)$.

\begin{theorem}[Liu--Jiang--Zhang {\cite[Cor.~4]{LJZ}}]\label{thm:interp}
Let $m,K\ge1$ be integers and $w_0,v_0,\theta$ positive rationals with
\begin{equation}\label{eq:interp-hyp}
\theta<1,\qquad K\frac{w_0}{v_0}\theta^m<1.
\end{equation}
There are successive lower thresholds for positive rationals $w_1,\dots,w_m$, the $i$-th depending only on
$(m,K,w_0,v_0,\theta)$ and $w_1,\dots,w_{i-1}$, with the following property. Put $W=(w_0,w_1,\dots,w_m)$ and
$V=(v_0,w_1/\theta,\dots,w_m/\theta)$. There is an integer $R\ge1$, depending only on $m$, $K$, $W$ and $V$, such that for all
pairwise distinct $y_0,\dots,y_{K-1}\in\CC^\times$ and all $\zeta_{ji}\in\CC$ $(0\le j<K$, $1\le i\le m)$ the map
\begin{gather*}
\cP_W(H)\to\bigoplus_{j=0}^{K-1}\cJ_V(H),\\
P\mapsto\Bigl(P\bigl(y_j(1+t),\ \zeta_{j1}+u_1+\log(1+t),\ \dots,\ \zeta_{jm}+u_m+\log(1+t)\bigr)\Bigr)_{j<K}
\end{gather*}
is surjective for every $H=NR$ with $N\ge N_0$, where $N_0$ may depend on the $y_j$ and $\zeta_{ji}$.
\end{theorem}

The case $y_j=1$ for all $j$, with $\zeta_{0i},\dots,\zeta_{K-1,i}$ pairwise distinct for each $i$ and the
additional hypothesis $K\theta^m<1$, is the theorem of OpenAI \cite[Thm.~2.1]{OAI} used by Yu. The proof in
\cite{LJZ} follows \cite[\S2]{OAI}. Theorem~\ref{thm:interp}, in exactly this form, is also proved in Lean in
\cite{RLog}; see Section~\ref{sec:lean}.

What matters for us is the order of quantifiers. The hypotheses \eqref{eq:interp-hyp} involve only
$(m,K,w_0,v_0,\theta)$; the thresholds for the weights do not depend on the centres; and only $N_0$ depends on the
centres. Theorem~\ref{thm:interp} needs neither $K\theta^m<1$ nor distinct $\zeta_{ji}$.

\subsection{Set-up}
Fix $r=r_1/r_2$ with coprime positive integers $r_1,r_2$, $r\ne1$, and put $\xi=\log r$. Fix an integer $b\ge2$ and
a real $\nu>1$, and assume, for a contradiction, that \eqref{eq:A} has infinitely many solutions $(n,p)$. For large
$n$ we have $2b^{-n\nu}<b^{-n}$, so each large $n$ occurs with at most one $p$; hence there are solutions with $n$
arbitrarily large.

Fix integers $m,K\ge1$ and positive rationals $w_0,v_0,\theta,F$ satisfying \eqref{eq:interp-hyp} and $F>2/\theta$;
they are chosen in Section~\ref{sec:proof}. Choose $m$ solutions $(n_i,p_i)$ of \eqref{eq:A} with $n_i\ge1$ and put
\[
q_i=b^{n_i},\qquad w_i=\lceil\log q_i\rceil\in\ZZ_{\ge1},\qquad w_*=\min_iw_i,\qquad e(a)=\sum_{i=1}^mn_ia_i,
\]
for $a\in\NN^m$,
so that $\prod_iq_i^{a_i}=b^{e(a)}$ and $|\xi-p_i/q_i|\le q_i^{-\nu}$. We assume that $w_1,\dots,w_m$ exceed the
thresholds of Theorem~\ref{thm:interp}; this is possible since $n_i$ can be taken arbitrarily large. Truncate the
logarithm: for $1\le i\le m$ put
\begin{gather*}
T_i=\Bigl\lceil\frac{Fw_i}{v_0}\Bigr\rceil,\qquad G_i(t)=\sum_{1\le k<T_i}\frac{(-1)^{k-1}}kt^k,\\
L_i=\operatorname{lcm}(1,\dots,T_i-1),\qquad D_H=\prod_{i=1}^mL_i^{\lfloor H/w_i\rfloor},
\end{gather*}
with $L_i=1$ if $T_i=1$.

\begin{lemma}\label{lem:trunc}
Let $H=NR$ with $N\ge N_0$, where $R$ and $N_0$ are as in Theorem~\ref{thm:interp} for $y_j=r^j$ and
$\zeta_{ji}=jp_i/q_i$. Then the map
\[
P\mapsto\Bigl(P\bigl(r^j(1+t),\ jp_1/q_1+G_1(t)+u_1,\ \dots,\ jp_m/q_m+G_m(t)+u_m\bigr)\Bigr)_{j<K}
\]
from $\cP_W(H)$ to $\bigoplus_{j<K}\cJ_V(H)$
is surjective.
\end{lemma}

\begin{proof}
The numbers $y_j=r^j$ are nonzero and pairwise distinct since $r>0$ and $r\ne1$. Put $\tau_i=G_i-\log(1+t)$. Then
$\tau_i$ is divisible by $t^{T_i}$, so every monomial of $\tau_i$ has $V$-weight at least
$v_0T_i\ge Fw_i>2w_i/\theta>w_i/\theta=v_i$. Hence the substitution $\varphi:u_i\mapsto u_i+\tau_i(t)$ sends a
monomial $t^su^\beta$ to a series of $V$-weight at least $v_0s+\sum_iv_i\beta_i$, and so does its inverse
$u_i\mapsto u_i-\tau_i$. Thus $\varphi$ induces an automorphism of $\cJ_V(H)$. Our map is the map of
Theorem~\ref{thm:interp} followed by $\varphi$ in every component.
\end{proof}

We call the values $H=NR$, $N\ge N_0$, of Lemma~\ref{lem:trunc} \emph{admissible}; they are unbounded.

\subsection{The matrix}
Represent the map of Lemma~\ref{lem:trunc} in monomial bases. The columns are indexed by $\sigma=(h,\alpha)\in
\NN\times\NN^m$ with $w_0h+w\cdot\alpha\le H$, the rows by $\rho=(j,s,\beta)$ with $0\le j<K$, $s\in\NN$,
$\beta\in\NN^m$ and $v_0s+(w\cdot\beta)/\theta<H$, and the entries are
\begin{equation}\label{eq:entry}
\cM_H(\rho,\sigma)=[t^su^\beta]\ r^{jh}(1+t)^h\prod_{i=1}^m\Bigl(j\frac{p_i}{q_i}+G_i(t)+u_i\Bigr)^{\alpha_i}.
\end{equation}
Let $M$ be the number of rows. By Lemma~\ref{lem:trunc} the matrix has rank $M$ for every admissible $H$. We fix $M$
columns on which the minor is nonzero, write $\cM_H$ also for this $M\times M$ submatrix, and put
$\Delta_H=\det\cM_H\ne0$. Let
\[
\wbar=\frac1{MH}\sum_\rho w\cdot\beta_\rho,\qquad N_A(H)=\#\{a\in\NN^m:\ w\cdot a\le AH\}\quad(0<A<1).
\]

\begin{lemma}[{\cite[Lemma~2.2]{Yu}}]\label{lem:count}
As $H\to\infty$ with all other data fixed,
\[
M\sim\frac{K\theta^mH^{m+1}}{(m+1)!\,v_0\prod_iw_i},\qquad N_A(H)\sim\frac{(AH)^m}{m!\prod_iw_i},
\]
and $0\le\wbar\le\theta$ for every $H$.
\end{lemma}

\begin{proof}
The row and column sets are the same as in \cite{Yu}; they do not involve $r$. Each row has
$w\cdot\beta_\rho<\theta(H-v_0s_\rho)\le\theta H$, which gives $0\le\wbar\le\theta$. After scaling by $1/H$, the
counts $M/H^{m+1}$ and $N_A(H)/H^m$ are Riemann sums for $K$ times the volume of
$\{(s,\beta)\in[0,\infty)^{1+m}:v_0s+w\cdot\beta/\theta\le1\}$ and for the volume of
$\{a\in[0,\infty)^m:w\cdot a\le A\}$, whose boundaries have measure zero.
\end{proof}

\section{The twisted row decomposition and the arithmetic lower bound}\label{sec:arith}

\subsection{Clearing denominators}
As in \cite[Lemma~7]{LJZ}, multiply column $\sigma=(h,\alpha)$ of $\cM_H$ by $r_2^{(K-1)h}b^{e(\alpha)}$ and row
$\rho=(j,s,\beta)$ by $D_Hb^{-e(\beta)}$, and call the result $\widetilde\cM_H$:
\[
\widetilde\cM_H(\rho,\sigma)=D_H\,r_2^{(K-1)h}\,b^{e(\alpha)-e(\beta)}\,\cM_H(\rho,\sigma).
\]
If $\beta\not\le\alpha$ the entry \eqref{eq:entry} is zero. If $\beta\le\alpha$, taking the coefficient of $u^\beta$ in
\eqref{eq:entry} gives $\binom\alpha\beta\prod_i(jp_i/q_i+G_i)^{\alpha_i-\beta_i}$; the factor
$\prod_iq_i^{\alpha_i-\beta_i}=b^{e(\alpha)-e(\beta)}$ clears the $q_i$, and
$r_2^{(K-1)h}r^{jh}=r_1^{jh}r_2^{(K-1-j)h}$. Hence
\begin{equation}\label{eq:cleared}
\widetilde\cM_H(\rho,\sigma)=D_H\,r_1^{jh}r_2^{(K-1-j)h}\binom\alpha\beta\,[t^s]\,(1+t)^h\prod_{i=1}^m
\bigl(jp_i+q_iG_i(t)\bigr)^{\alpha_i-\beta_i}.
\end{equation}
This is \cite[(19)]{LJZ} with $q_i=b^{n_i}$. Since $0\le j\le K-1$, the only denominators on the right come from
the coefficients of the $G_i$.

\subsection{The row decomposition}
Put $\cA_H=\{a\in\NN^m:w\cdot a\le H\}$ and let $\cL_H=\{0,\dots,K-1\}\times\cA_H\times\{0,\dots,\lfloor H/w_0\rfloor\}$
be the set of \emph{labels}. For a label $\lambda=(j',a,\ell)$ define a vector indexed by the selected columns,
\[
v_\lambda(h,\alpha)=\begin{cases}r_1^{j'h}\,r_2^{(K-1-j')h}\binom h\ell\binom\alpha a\prod_{i=1}^m(j'p_i)^{\alpha_i-a_i}
&\text{if }a\le\alpha\text{ and }\ell\le h,\\0&\text{otherwise.}\end{cases}
\]
Its entries are integers, and it depends only on the label, not on a row. The factor $r_1^{j'h}r_2^{(K-1-j')h}$
depends only on $j'$ and on the column; this is the only difference from Yu's vectors \cite[\S3.2]{Yu}.

\begin{lemma}[twisted row decomposition]\label{lem:rowdec}
For a row $\rho=(j,s,\beta)$ and a label $\lambda=(j',a,\ell)$ put
\[
c_{\rho,\lambda}=\begin{cases}D_H\binom a\beta\,[t^{s-\ell}]\prod_{i=1}^mG_i(t)^{a_i-\beta_i}&\text{if }j'=j,\ a\ge\beta
\text{ and }\ell\le s,\\0&\text{otherwise.}\end{cases}
\]
Then $c_{\rho,\lambda}\in\ZZ$, and the row $\rho$ of $\widetilde\cM_H$ is
\begin{equation}\label{eq:rowdec}
\widetilde\cM_H(\rho,\cdot)=\sum_{\lambda=(j',a,\ell)\in\cL_H}b^{\max\{0,\,e(a)-e(\beta)\}}\,c_{\rho,\lambda}\,
v_\lambda.
\end{equation}
Whenever $c_{\rho,\lambda}\ne0$ we have $a\ge\beta$, so the exponent of $b$ is $e(a)-e(\beta)\ge0$.
\end{lemma}

\begin{proof}
Fix a selected column $\sigma=(h,\alpha)$ with $\beta\le\alpha$ (otherwise both sides vanish at $\sigma$, since
$v_\lambda(\sigma)\ne0$ and $c_{\rho,\lambda}\ne0$ force $\beta\le a\le\alpha$). Expand each factor of
\eqref{eq:cleared} binomially,
\[
\bigl(jp_i+q_iG_i\bigr)^{\alpha_i-\beta_i}=\sum_{a_i=\beta_i}^{\alpha_i}\binom{\alpha_i-\beta_i}{a_i-\beta_i}
(q_iG_i)^{a_i-\beta_i}(jp_i)^{\alpha_i-a_i},
\]
write $(1+t)^h=\sum_\ell\binom h\ell t^\ell$, and use $\binom\alpha\beta\binom{\alpha-\beta}{a-\beta}=
\binom\alpha a\binom a\beta$ and $\prod_iq_i^{a_i-\beta_i}=b^{e(a)-e(\beta)}$. This gives
\begin{multline*}
\widetilde\cM_H(\rho,\sigma)=\sum_{\beta\le a\le\alpha}\ \sum_{\ell\le\min(s,h)}b^{e(a)-e(\beta)}
\Bigl[D_H\binom a\beta[t^{s-\ell}]\prod_iG_i^{a_i-\beta_i}\Bigr]\\
\cdot r_1^{jh}r_2^{(K-1-j)h}\binom h\ell\binom\alpha a\prod_i(jp_i)^{\alpha_i-a_i}.
\end{multline*}
The bracket is $c_{\rho,(j,a,\ell)}$ and the remaining factor is $v_{(j,a,\ell)}(\sigma)$. Since the column satisfies
$w_0h+w\cdot\alpha\le H$, the conditions $a\le\alpha$ and $\ell\le h$ imply $a\in\cA_H$ and $\ell\le\lfloor H/w_0\rfloor$,
so $(j,a,\ell)\in\cL_H$; extending the sum to all of $\cL_H$ adds only zero terms.

For integrality: $a\in\cA_H$ gives $a_i-\beta_i\le a_i\le\lfloor H/w_i\rfloor$, and $L_iG_i\in\ZZ[t]$. So
$L_i^{\lfloor H/w_i\rfloor}G_i^{a_i-\beta_i}\in\ZZ[t]$ and $D_H[t^{s-\ell}]\prod_iG_i^{a_i-\beta_i}\in\ZZ$.
\end{proof}

\subsection{Common-base divisibility}
The following lemma is Yu's \cite[Lemma~3.1]{Yu}; we include the short proof.

\begin{lemma}[Yu]\label{lem:yu}
Let $\mathsf R$ be a commutative ring, $b\in\mathsf R$, and $I$, $I'$, $J$ finite sets with $|I|=|I'|$. Let $U$ be an
$I\times I'$ matrix over $\mathsf R$ whose rows are $U_i=\sum_{j\in J}b^{e(i,j)}c_{i,j}v_j$ with $c_{i,j}\in\mathsf R$,
$v_j\in\mathsf R^{I'}$ and
$e(i,j)\in\NN$. Let $e_0:I\to\NN$, $e_1:J\to\NN$, $A_0\in\NN$ and $J_{\mathrm{low}}\subseteq J$, and assume:
\begin{itemize}
\item if $c_{i,j}\ne0$ then $e(i,j)=e_1(j)-e_0(i)$;
\item $e_1(j)\ge A_0$ for every $j\in J\setminus J_{\mathrm{low}}$.
\end{itemize}
Then $b^\kappa$ divides $\det U$ \textup{(}for any identification of $I'$ with $I$\textup{)}, where $\kappa=\max\{0,\ (|I|-|J_{\mathrm{low}}|)A_0-\sum_{i\in I}e_0(i)\}$.
\end{lemma}

\begin{proof}
Write $U=CV$, where $C$ is the $I\times J$ matrix with entries $b^{e(i,j)}c_{i,j}$ and $V$ is the $J\times I$ matrix
with rows $v_j$. By the Cauchy--Binet formula, $\det U$ is a sum of terms $\pm\det V_{Z,I'}\prod_{i\in I}
b^{e(i,\tau(i))}c_{i,\tau(i)}$ over subsets $Z\subseteq J$ with $|Z|=|I|$ and bijections $\tau:I\to Z$. In a nonzero
term, the exponent of $b$ is $\sum_ie(i,\tau(i))=\sum_{j\in Z}e_1(j)-\sum_ie_0(i)$. At least $|I|-|J_{\mathrm{low}}|$
elements of $Z$ lie outside $J_{\mathrm{low}}$, and $e_1\ge0$ on the others, so this exponent is at least
$(|I|-|J_{\mathrm{low}}|)A_0-\sum_ie_0(i)$; it is also nonnegative. Hence $b^\kappa$ divides every term.
\end{proof}

\subsection{The arithmetic lower bound}
Put $\Lambda=4\log2$. We use the classical bound $\log\operatorname{lcm}(1,\dots,N)\le\Lambda N$ for $N\ge0$,
which follows from $\operatorname{lcm}(1,\dots,N)<3^N$ for $N\ge1$
\cite{Han72}.

\begin{proposition}\label{prop:arith}
Let $0<A<1$ and $0<\eta<1$. If
\begin{equation}\label{eq:labelcap}
K\bigl(1+\lfloor H/w_0\rfloor\bigr)N_A(H)\le\eta M,
\end{equation}
then
\begin{equation}\label{eq:arith}
\frac{\log|\Delta_H|}{MH}\ge-\bigl(1-A(1-\eta)\bigr)-\Ear,\qquad
\Ear=\frac{\Lambda Fm}{v_0}+\frac1{w_*}+\frac{(K-1)\log r_2}{w_0}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Divisibility.} Let $\cL_{\mathrm{low}}=\{(j',a,\ell)\in\cL_H:w\cdot a\le AH\}$; then
$|\cL_{\mathrm{low}}|\le K(1+\lfloor H/w_0\rfloor)N_A(H)\le\eta M$. For a label outside $\cL_{\mathrm{low}}$ we have
$w\cdot a>AH>0$, so $a\ne0$, and since $w_i<\log q_i+1$,
\[
e(a)\log b=\sum_ia_i\log q_i>\sum_ia_i(w_i-1)=w\cdot a-|a|\ge w\cdot a-\frac{w\cdot a}{w_*}\ge AH-\frac H{w_*},
\]
using $w\cdot a\le H$ (as $a\in\cA_H$) and $w_*\ge1$. Let $A_0=\max\{0,\lceil(AH-H/w_*)/\log b\rceil\}$, so that
$e(a)\ge A_0$ off $\cL_{\mathrm{low}}$. Apply Lemma~\ref{lem:yu} with $\mathsf R=\ZZ$, $I$ the rows, $I'$ the selected columns, $J=\cL_H$,
$e_0(\rho)=e(\beta_\rho)$, $e_1(j',a,\ell)=e(a)$ and $J_{\mathrm{low}}=\cL_{\mathrm{low}}$; its hypotheses hold by
Lemma~\ref{lem:rowdec}. Since $\det\widetilde\cM_H$ is a nonzero integer,
\begin{align*}
\log|\det\widetilde\cM_H|\ge\kappa\log b&\ge(1-\eta)M\Bigl(AH-\frac H{w_*}\Bigr)-\sum_\rho e(\beta_\rho)\log b\\
&\ge(1-\eta)MAH-\frac{MH}{w_*}-\sum_\rho e(\beta_\rho)\log b.
\end{align*}
(If $AH-H/w_*<0$ the middle expression is negative and the inequality holds because the left side is $\ge0$.)

\emph{Undoing the scaling.} By definition,
\begin{multline*}
\log|\det\widetilde\cM_H|=M\log D_H+\sum_\sigma\bigl[(K-1)h_\sigma\log r_2+e(\alpha_\sigma)\log b\bigr]\\
-\sum_\rho e(\beta_\rho)\log b+\log|\Delta_H|.
\end{multline*}
The terms $\sum_\rho e(\beta_\rho)\log b$ cancel. Each selected column has $e(\alpha)\log b=\sum_i\alpha_i\log q_i\le
w\cdot\alpha\le H$ and $h\le H/w_0$, so the column sum is at most $MH(1+(K-1)\log r_2/w_0)$.

\emph{The factor $D_H$.} Since $T_i-1<Fw_i/v_0$, we get $\log D_H\le\sum_i(H/w_i)\Lambda(T_i-1)<H\Lambda Fm/v_0$.

Combining the three displays and dividing by $MH$ gives \eqref{eq:arith}.
\end{proof}

The gain $A(1-\eta)$ comes from the powers of $b$ and does not interact with the clearing costs. Compared with
\cite{Yu}, the only new cost is $(K-1)\log r_2/w_0$, coming from the powers of $r_2$ (it is the cost of
\cite[(18)]{LJZ}); it is at most $(CB)^m\log r_2$
in the choice of Section~\ref{sec:proof}, and the cost $\Lambda Fm/v_0$ of $D_H$ is the same as in \cite{OAI,Yu}.

\section{The analytic upper bound}\label{sec:analytic}

This is the bound of \cite[\S\S3.2--3.4]{OAI} and \cite[Prop.~2.3]{Yu}, adapted to logarithms as in \cite[\S5]{LJZ}.
Yu proves it for every $\nu>0$, whereas \cite{OAI,LJZ} state it under $\nu>2$. We include the proof in the
logarithmic setting for completeness, and to make visible that the constants do not depend on $A$, $\eta$ or
$\theta$. Put $c_0=(\log2)/4$ and $\rbar=1+\max(r_1,r_2)$.

\begin{proposition}\label{prop:analytic}
Let $0<A<1$ and $0<\eta<1$. For every admissible $H$,
\begin{equation}\label{eq:analytic}
\frac{\log|\Delta_H|}{MH}\le\Ean+\varrho_H+\max\Bigl\{-\frac{c_0\eta^2M}{HN_A(H)},\ -\nu\bigl(A(1-\eta)-\wbar\bigr)
\Bigr\},
\end{equation}
where
\begin{gather*}
\Ean=\frac\nu F+\frac{2\log2}{v_0}+\frac{100K\rbar}{w_0}+\frac{\log4+\log K+\nu+\log(200K\rbar)}{w_*},\\
\varrho_H=\frac{\log M+\log Q_H+3}H,
\end{gather*}
and $Q_H=(\lfloor H\rfloor+1)^{2m}(\lfloor H/v_0\rfloor+1)$. In particular $\varrho_H\to0$ as $H\to\infty$, uniformly in the
choice of columns.
\end{proposition}

\begin{proof}
\emph{Step 1: translation.} For a column $P=Y^hX^\alpha$ and $a\in\NN^m$ put
\[
f_{a,P}(z)=[u^a]\,P(e^z,z+u_1,\dots,z+u_m)=\binom\alpha a\,e^{hz}z^{|\alpha|-|a|}.
\]
Let $z_j(t)=j\xi+\log(1+t)$, $\varepsilon_{ji}=j(p_i/q_i-\xi)$ and $\tau_i=G_i-\log(1+t)$. Then $e^{z_j(t)}=r^j(1+t)$
exactly, and $jp_i/q_i+G_i+u_i=z_j+U_i$ with $U_i=u_i+\varepsilon_{ji}+\tau_i$. Hence, for $\rho=(j,s,\beta)$,
\[
\cM_H(\rho,P)=[t^su^\beta]\,P(e^{z_j},z_j+U)=[t^s]\sum_af_{a,P}(z_j(t))\,[u^\beta]U^a,
\]
and $[u^\beta]U^a=\binom a\beta\prod_i(\varepsilon_{ji}+\tau_i)^{a_i-\beta_i}$. Expanding binomially in
$\gamma\le a-\beta$ and taking $[t^s]$,
\begin{equation}\label{eq:transl}
\cM_H(\rho,P)=\sum_{\substack{a\ge\beta\\w\cdot a\le H}}\ \sum_{\gamma\le a-\beta}\ \sum_{k\le s}\chi_{\rho;a,\gamma,k}\,
[t^{s-k}]f_{a,P}(z_j(t)),
\end{equation}
where
\[
\chi_{\rho;a,\gamma,k}=\binom a\beta\binom{a-\beta}\gamma\prod_i\varepsilon_{ji}^{a_i-\beta_i-\gamma_i}\,[t^k]\tau^\gamma.
\]
Here we used that $f_{a,P}=0$ unless $a\le\alpha$, and then $w\cdot a\le H$. The scalars $\chi$ do not depend on $P$.
So each row of $\cM_H$ is a linear combination, with at most $Q_H$ terms, of \emph{test rows}
$\bigl([t^\ell]f_{a,P}(z_j(t))\bigr)_P$ with $a\ge\beta$, $w\cdot a\le H$ and $\ell\le s$.

We bound $\chi$. If $\chi_{\rho;a,\gamma,k}\ne0$ then $\sum_i\gamma_iT_i\le k\le s<H/v_0$, since $t^{T_i}$ divides
$\tau_i$; with $T_i\ge Fw_i/v_0$ this gives $w\cdot\gamma<H/F$. On $|t|=1/2$ we have
$|\tau_i|\le\sum_{k\ge1}2^{-k}/k=\log2<1$, so $|[t^k]\tau^\gamma|\le2^k\le2^{H/v_0}$. Next,
$|\varepsilon_{ji}|\le(K-1)|\xi-p_i/q_i|\le Kq_i^{-\nu}<Ke^{\nu-\nu w_i}$, because $w_i<\log q_i+1$ and $\nu>0$. Finally
$\binom a\beta\binom{a-\beta}\gamma\le4^{|a|}$ and $|a|\le w\cdot a/w_*\le H/w_*$. Since $\log K+\nu\ge0$,
\begin{align}
\log|\chi_{\rho;a,\gamma,k}|&\le|a|\log4+\sum_i(a_i-\beta_i-\gamma_i)(\log K+\nu-\nu w_i)+\frac{H\log2}{v_0}\notag\\
&\le-\nu\,w\cdot(a-\beta)+H\Bigl(\frac\nu F+\frac{\log2}{v_0}+\frac{\log4+\log K+\nu}{w_*}\Bigr).\label{eq:chi}
\end{align}

\emph{Step 2: collisions.} Put $R'=100K\rbar$. Since $|\xi|\le\max(\log r_1,\log r_2)<\rbar$, on $|t|=1/2$ we have
$|z_j(t)|\le(K-1)\rbar+\log2<R'/2$. On $|z|\le R'$, using $h\le H/w_0$, $|\alpha|\le w\cdot\alpha/w_*\le H/w_*$ and
$\binom\alpha a\le2^{|\alpha|}$,
\[
|f_{a,P}(z)|\le2^{|\alpha|}e^{hR'}R'^{|\alpha|}\le\exp\Bigl(H\Bigl(\frac{R'}{w_0}+\frac{\log(2R')}{w_*}\Bigr)\Bigr)
=:e^{H\Ehol}.
\]
Write $f_{a,P}(z)=\sum_d\phi_{a,d,P}(z/R')^d$. By Cauchy's estimate $|\phi_{a,d,P}|\le e^{H\Ehol}$, and since
$|z_j(t)/R'|\le1/2$ on $|t|=1/2$ we get $|[t^\ell](z_j(t)/R')^d|\le2^\ell2^{-d}$.

Fix, for every row $\rho$, a choice of $(a_\rho,\ell_\rho)$, and let $\mathsf T$ be the $M\times M$ matrix whose row $\rho$ is
the test row $([t^{\ell_\rho}]f_{a_\rho,P}(z_{j_\rho}(t)))_P$. Expanding each test row in $d$ and $\det\mathsf T$ multilinearly
over tuples $(d_\rho)_\rho$, we get
\[
\det\mathsf T=\sum_{(d_\rho)}\det\bigl[\phi_{a_\rho,d_\rho,P}\bigr]_{\rho,P}\ \prod_\rho[t^{\ell_\rho}]
\bigl(z_{j_\rho}(t)/R'\bigr)^{d_\rho}.
\]
The row $(\phi_{a,d,P})_P$ depends only on $(a,d)$, not on $j$. So a tuple in which two rows have the same
$(a_\rho,d_\rho)$ contributes zero. If $n_a$ rows have $a_\rho=a$, their $d_\rho$ are then distinct, so
$\sum_\rho d_\rho\ge\sum_a\binom{n_a}2$. Writing $2^{-d}=2^{-d/2}2^{-d/2}$, summing one factor over all tuples and
bounding the other by $2^{-\sum_a\binom{n_a}2/2}$, and using $\ell_\rho\le s_\rho<H/v_0$,
\[
|\det\mathsf T|\le M!\,(1-2^{-1/2})^{-M}\,2^{M/4}\exp\Bigl(-c_0\sum_an_a^2+MH\Bigl(\frac{\log2}{v_0}+\Ehol\Bigr)\Bigr).
\]

\emph{Step 3: dichotomy.} By \eqref{eq:transl}, $\Delta_H$ is a sum of at most $Q_H^M$ terms
$\bigl(\prod_\rho\chi_\rho\bigr)\det\mathsf T$. By \eqref{eq:chi} and Step~2, and since $\log(2R')=\log(200K\rbar)$, each
term has modulus at most
\[
M!\,(1-2^{-1/2})^{-M}\,2^{M/4}\exp\Bigl(MH\Ean-c_0\sum_an_a^2-\nu\sum_\rho w\cdot(a_\rho-\beta_\rho)\Bigr).
\]
If at least $\eta M$ rows have $w\cdot a_\rho\le AH$, these rows use at most $N_A(H)$ values of $a$, and by
Cauchy--Schwarz $\sum_an_a^2\ge(\eta M)^2/N_A(H)$; we drop the last term, which is $\le0$ since $a_\rho\ge\beta_\rho$.
Otherwise more than $(1-\eta)M$ rows have $w\cdot a_\rho>AH$, so $\sum_\rho w\cdot a_\rho>(1-\eta)MAH$ and
$\sum_\rho w\cdot(a_\rho-\beta_\rho)>MH(A(1-\eta)-\wbar)$; we drop the collision term. Summing over the at most $Q_H^M$
terms, taking logarithms, dividing by $MH$ and using $\log M!\le M\log M$ and $(\log2)/4-\log(1-2^{-1/2})<3$ gives
\eqref{eq:analytic}. Since $M$ and $Q_H$ grow polynomially in $H$ (Lemma~\ref{lem:count}), $\varrho_H\to0$.
\end{proof}

The bound holds for all $(A,\eta)\in(0,1)^2$ with constants independent of $A$, $\eta$ and $\theta$, so it can be used
in Yu's regime. The only constant that depends on $r$ is $\rbar$, in the radius $R'$.

\section{Choice of parameters and proof of Theorem~\ref{thm:A}}\label{sec:proof}

\begin{lemma}[{\cite[Lemma~4.1]{Yu}}]\label{lem:params}
For every real $\nu>1$ there are rationals $\theta,A,B,C,\eta$ with $\theta,A,B,\eta\in(0,1)$ and $C>1$ such that
\begin{equation}\label{eq:wedge}
A^2<\theta<A<B<\min\Bigl\{\frac1C,\ C\theta\Bigr\},\qquad C>\frac A\theta,\qquad C\theta<1,
\end{equation}
and
\begin{equation}\label{eq:gap}
g:=\nu\bigl(A(1-\eta)-\theta\bigr)-\bigl(1-A(1-\eta)\bigr)>0.
\end{equation}
\end{lemma}

\begin{proof}
Choose a rational $\omega\in(1/2,\nu/(\nu+1))$, a nonempty interval since $\nu>1$. For a small rational $\delta>0$ put
$\theta=1-\delta$ and $A=1-\omega\delta$. Then $0<\theta<A<1$,
$\theta-A^2=(2\omega-1)\delta-\omega^2\delta^2>0$ and $\nu(A-\theta)-(1-A)=(\nu-(\nu+1)\omega)\delta>0$ for $\delta$
small. Since $A^2<\theta$, the interval $(A/\theta,1/A)$ is nonempty; choose a rational $C$ in it. Then $C>A/\theta>1$,
$C\theta<\theta/A<1$, $CA<1$ and $A<C\theta$, so we may choose a rational $B\in(A,\min\{1/C,C\theta\})$. Finally,
$\nu(A-\theta)-(1-A)>0$ persists after replacing $A$ by $A(1-\eta)$ for a small rational $\eta\in(0,1)$.
\end{proof}

The conditions \eqref{eq:wedge} imply $CA<1$, $CB<1$, $B>A$ and $C\theta>B$; these are the four inequalities used
below.

\begin{remark}\label{rem:regime}
In Yu's regime $\theta$ is close to $1$, $A$ is close to $\sqrt\theta$ and $K=\lfloor C^m\rfloor$ grows exponentially.
The choices $K=\lfloor C^m\rfloor$, $w_0=B^{-m}$, $v_0=2K\theta^mw_0$ below are those of \cite[\S3]{LJZ}, and
checking that Theorem~\ref{thm:interp} applies is routine: its hypotheses \eqref{eq:interp-hyp} involve only
$(m,K,w_0,v_0,\theta)$ and we take $Kw_0\theta^m/v_0=1/2$ exactly, for every $\theta<1$. The weight thresholds are fixed
after $(m,K,w_0,v_0,\theta)$ and before the centres $(r^j,jp_i/q_i)$, which are fixed after the weights; only $N_0$
depends on the centres, and it enters only through the limit $H\to\infty$. Theorem~\ref{thm:interp} does not require distinct additive centres, so $p_i\ne0$ is not needed (and
$K\theta^m\le(C\theta)^m<1$ holds anyway).
The regime enters only through the limits in step~3 below: the label count needs $CA<1$, the collision term needs
$B>A$, $v_0\to\infty$ needs $C\theta>B$, and $K/w_0\to0$ needs $CB<1$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Taking $p=\lfloor b^n\xi\rfloor$ shows $|\xi-p/b^n|<b^{-n}$ for every $n$, so $\mu_b(\xi)\ge1$; it suffices to prove
the finiteness statement. Suppose \eqref{eq:A} has infinitely many solutions for some $\nu>1$, and choose the data in
the following order.
\begin{enumerate}
\item Choose $\theta,A,B,C,\eta$ by Lemma~\ref{lem:params}, and put $\varepsilon_0=\min\{g/2,1/2\}$.
\item Choose a rational $F>2/\theta$ with $\nu/F<\varepsilon_0/3$.
\item For an integer $m\ge1$ put $K=\lfloor C^m\rfloor$, $w_0=B^{-m}$ and $v_0=2K\theta^mw_0$, all rational. Then
$Kw_0\theta^m/v_0=1/2$, so \eqref{eq:interp-hyp} holds whenever $K\ge1$. As $m\to\infty$:
\begin{itemize}
\item $K/w_0\le(CB)^m\to0$;
\item $v_0\ge2(C^m-1)(\theta/B)^m\to\infty$ exponentially, since $C\theta/B>1$ and $\theta/B<1$; so $m/v_0\to0$;
\item $2(m+1)KA^m\le2(m+1)(CA)^m\to0$;
\item $\Gamma:=\eta^2(B/A)^m/(2(m+1))\to\infty$.
\end{itemize}
Fix $m$ so large that $K\ge1$ and
\begin{gather}
c_0\Gamma>2,\qquad 2(m+1)KA^m<\frac\eta2,\label{eq:mcond}\\
\frac{\Lambda Fm+2\log2}{v_0}+\frac{100K\rbar+(K-1)\log r_2}{w_0}<\frac{\varepsilon_0}3.\label{eq:mcond2}
\end{gather}
\item Choose solutions $(n_i,p_i)$ of \eqref{eq:A}, $i=1,\dots,m$, successively with $n_i$ increasing, so that each
$w_i=\lceil n_i\log b\rceil$ exceeds the $i$-th threshold of Theorem~\ref{thm:interp} (which depends only on data
already fixed), and so that
\begin{equation}\label{eq:wcond}
\frac{1+\log4+\log K+\nu+\log(200K\rbar)}{w_*}<\frac{\varepsilon_0}3.
\end{equation}
This is possible because \eqref{eq:A} has solutions with $n$ arbitrarily large. The centres $(r^j,jp_i/q_i)$ are now
fixed.
\item Let $H\to\infty$ through the admissible values $H=NR$, $N\ge N_0$, of Lemma~\ref{lem:trunc}.
\end{enumerate}

By Lemma~\ref{lem:count}, at fixed data and using $v_0=2K\theta^mw_0$,
\begin{gather*}
\frac{\eta^2M}{HN_A(H)}\to\frac{\eta^2K\theta^m}{(m+1)v_0A^m}=\Gamma,\\
\frac{K(1+\lfloor H/w_0\rfloor)N_A(H)}M\to\frac{(m+1)v_0A^m}{w_0\theta^m}=2(m+1)KA^m<\frac\eta2.
\end{gather*}
So for every large admissible $H$, \eqref{eq:labelcap} holds and $c_0\eta^2M/(HN_A(H))>2$. By
\eqref{eq:mcond2}, \eqref{eq:wcond} and step~2,
\begin{multline*}
E:=\Ean+\Ear=\frac\nu F+\frac{\Lambda Fm+2\log2}{v_0}+\frac{100K\rbar+(K-1)\log r_2}{w_0}\\
+\frac{1+\log4+\log K+\nu+\log(200K\rbar)}{w_*}<\varepsilon_0.
\end{multline*}
Let $\Phi_H$ be the maximum in \eqref{eq:analytic}. For large admissible $H$, Propositions~\ref{prop:arith}
and~\ref{prop:analytic} give
\[
-\bigl(1-A(1-\eta)\bigr)-\Ear\le\frac{\log|\Delta_H|}{MH}\le\Ean+\varrho_H+\Phi_H.
\]
If the first term realises the maximum, then $c_0\eta^2M/(HN_A(H))\le1-A(1-\eta)+E+\varrho_H<3/2+\varrho_H$, which
fails for large $H$ since the left side tends to $c_0\Gamma>2$. If the second term realises the maximum, then
$\nu(A(1-\eta)-\wbar)-(1-A(1-\eta))\le E+\varrho_H<g/2+\varrho_H$; but $\wbar\le\theta$ (Lemma~\ref{lem:count}) makes the
left side at least $g$, which again fails for large $H$. This contradiction proves Theorem~\ref{thm:A}.
\end{proof}

For the record, the inequalities used are: $\theta<1$ and $Kw_0\theta^m/v_0=1/2<1$ for Theorem~\ref{thm:interp};
$F>2/\theta$ for Lemma~\ref{lem:trunc}; $CA<1$, $B>A$, $C\theta>B$ and $CB<1$ for the limits in step~3; and $g>0$. The
constraints (11) of \cite{LJZ}, namely $\theta<A<B<1$, $C>1$, $CB<1$ and $B<C\theta<1$, follow from
\eqref{eq:wedge}. The thresholds in this argument are enormous: the exact choices of the proof of
Lemma~\ref{lem:params} computed by \texttt{code/params\_exact.py} give, for $\nu=1.01$, $\eta=2^{-17}$ and
$g=567/1677721600$, and the $m$ required by \eqref{eq:mcond} and \eqref{eq:mcond2} is then astronomically large. Nothing in the proof needs
$m$ to be small.

\section{Smooth denominators, convergents and digits}\label{sec:cor}

The deductions in this section use only Theorem~\ref{thm:A}. Lemma~\ref{lem:cover}, Step~1 of the proof of
Theorem~\ref{thm:B} and the proofs of Corollaries~\ref{cor:C} and~\ref{cor:D} are Yu's \cite[\S5]{Yu}, with $\pi$
replaced by $\log s$ or by $x$; Step~2 is an elementary transfer, and Step~4 is \cite[Cor.~12]{LJZ}. We include
them for completeness.

\begin{lemma}[{\cite[Lemma~5.1]{Yu}}]\label{lem:cover}
Let $S$ be a nonempty finite set of primes, $P_S=\prod_{\ell\in S}\ell$, and $J\ge1$ an integer. Let
$q=\prod_{\ell\in S}\ell^{e_\ell}$, $|e|=\sum_\ell e_\ell$ and $k=\lfloor|e|/J\rfloor+1$. Then
$\tilde b=\prod_{\ell\in S}\ell^{\lfloor e_\ell/k\rfloor+1}$ satisfies $1\le\tilde b\le P_S^J$, $q\mid\tilde b^k$ and
$q\le\tilde b^k\le qP_S^k$.
\end{lemma}

\begin{proof}
Since $e_\ell\le|e|<Jk$, each exponent $\lfloor e_\ell/k\rfloor+1$ is at most $J$. The rest follows from
$e_\ell\le(\lfloor e_\ell/k\rfloor+1)k\le e_\ell+k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\emph{Step 1: $x=\log s$.} Let $\xi=\log s$, let $S\ne\varnothing$ (for $S=\varnothing$ there is nothing to prove) and
$\varepsilon>0$. Put $\nu=1+\varepsilon/2$, choose $\delta>0$ with $\nu(1+\delta)<1+\varepsilon$, and an integer $J$
with $\log P_S/(J\log2)<\delta/2$. By Theorem~\ref{thm:A}, applied to each of the finitely many bases
$2\le\tilde b\le P_S^J$, there is $k_0$ such that $|\xi-p/\tilde b^k|>\tilde b^{-k\nu}$ for all $k\ge k_0$, all such
$\tilde b$ and all $p\in\ZZ$. Let $q\ge2$ be $S$-smooth, and let $k$ and $\tilde b$ be as in Lemma~\ref{lem:cover};
then $\tilde b\ge2$, and $k\ge\log q/(J\log P_S)\ge k_0$ for large $q$. From $2^{|e|}\le q$ we get
$k\le\log q/(J\log2)+1$, so $\log\tilde b^k\le\log q+k\log P_S\le(1+\delta)\log q$ for large $q$. Writing
$p/q=(p\tilde b^k/q)/\tilde b^k$ with integer numerator,
\[
\Bigl|\xi-\frac pq\Bigr|>\tilde b^{-k\nu}\ge q^{-\nu(1+\delta)}>q^{-1-\varepsilon}.
\]

\emph{Step 2: $x=u\xi+v$.} Write $u=u_1/u_2$ and $v=v_1/v_2$ in lowest terms with $u_2,v_2>0$. Given $p/q$, put
$P'=u_2(pv_2-v_1q)$ and $Q'=u_1v_2q$, replacing $(P',Q')$ by $(-P',-Q')$ if $u_1<0$. Then
$|\xi-P'/Q'|=|u_2/u_1|\,|x-p/q|$, and $Q'$ is $S'$-smooth with $S'=S\cup\{\text{primes dividing }u_1v_2\}$. Step~1
with $(S',\varepsilon/2)$ gives, for large $q$,
\[
\Bigl|x-\frac pq\Bigr|\ge\Bigl|\frac{u_1}{u_2}\Bigr|\,(|u_1|v_2)^{-1-\varepsilon/2}\,q^{-1-\varepsilon/2}>q^{-1-\varepsilon}.
\]

\emph{Step 3: consequences.} If $x=P_1/Q_1$ were rational, the pairs $(P_1b^n,Q_1b^n)$ would give error $0$ with
denominators that are $S$-smooth for $S$ the primes dividing $Q_1b$, contradicting Step~2; so $x\notin\QQ$. Taking
$S$ the primes dividing $b$ gives $\mu_b(x)\le1$, and rounding gives $\mu_b(x)\ge1$.

\emph{Step 4: linear combinations.} Let $D\ge1$ be a common denominator of the $c_k$. Then
$\sum_kc_k\log s_k=D^{-1}\log s$ with $s=\prod_ks_k^{Dc_k}\in\QQ_{>0}$, and $s\ne1$ because the sum is nonzero. (This
is \cite[Cor.~12]{LJZ}.)
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
If $P(q_k)\le P_0$ along a subsequence, let $S$ be the set of primes at most $P_0$. Theorem~\ref{thm:B} with
$\varepsilon=\delta/2$ gives $|x-p_k/q_k|>q_k^{-1-\delta/2}>q_k^{-1-\delta}$ for large $k$ in the subsequence, a
contradiction. The continued-fraction convergents of the irrational number $x$ satisfy $q_k\to\infty$ and
$|x-p_k/q_k|<q_k^{-2}$, so the first part applies with $\delta=1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
(a) Suppose $d_{n+1}=\dots=d_{n'}=d$ with $n'>n\ge1$. Put $p=(b-1)(d_0b^n+\sum_{k=1}^nd_kb^{n-k})+d$. Then
$p/((b-1)b^n)=d_0+\sum_{k\le n}d_kb^{-k}+\sum_{k>n}db^{-k}$, so
\[
\Bigl|x-\frac p{(b-1)b^n}\Bigr|=\Bigl|\sum_{k>n'}\frac{d_k-d}{b^k}\Bigr|\le b^{-n'}.
\]
The denominators $(b-1)b^n$ are $S$-smooth for $S$ the primes dividing $b(b-1)$. Theorem~\ref{thm:B} with
$\varepsilon/4$ gives, for large $n$, $|x-p/((b-1)b^n)|>((b-1)b^n)^{-1-\varepsilon/4}\ge b^{-(1+\varepsilon/2)n}$. Hence
$n'<(1+\varepsilon/2)n$. For $n>2/\varepsilon$ we have $\lfloor(1+\varepsilon)n\rfloor>(1+\varepsilon/2)n$, so the run
cannot reach $\lfloor(1+\varepsilon)n\rfloor$.

(b) Since $x$ is irrational, its expansion is not eventually constant, so the indices $k_1<k_2<\cdots$ with
$d_{k_j}\ne d_{k_j+1}$ form an infinite sequence. The digits $d_{k_j+1},\dots,d_{k_{j+1}}$ are equal, so by (a),
$k_{j+1}<(1+\varepsilon)k_j$ for large $j$, for every $\varepsilon>0$. Hence $(\log k_j)/j\to0$. If $j=C_b(N)$, then
$k_j\le N<k_{j+1}$ and $\log N/C_b(N)<(\log k_{j+1})/j\to0$. For a digit $d$, each change index $k_j\le N-1$ gives a
position in $\{k_j,k_j+1\}\subseteq\{1,\dots,N\}$ whose digit differs from $d$, and each position lies in at most two
such pairs; so $\#\{1\le k\le N:d_k\ne d\}\ge C_b(N-1)/2$. In base $2$, taking $d=1$ counts the zeros and $d=0$ the ones.
\end{proof}

\section{Remarks and exact checks}\label{sec:remarks}

\subsection*{Where the common base is used}
The hypothesis that all denominators are powers of one integer $b$ enters the proof at exactly one point: the
identity $\prod_iq_i^{a_i-\beta_i}=b^{e(a)-e(\beta)}$ in Lemma~\ref{lem:rowdec}, which makes the exponents of the
decomposition \eqref{eq:rowdec} differences $e_1(\lambda)-e_0(\rho)$ of a single integer-valued function, as
Lemma~\ref{lem:yu} requires. For denominators without a common base the argument gives nothing beyond $\mu=2$, as
it must by Dirichlet's theorem.

\subsection*{What the method does not give}
The proof is ineffective: the threshold $N_0$ in Theorem~\ref{thm:interp} is not explicit, and the argument is by
contradiction from $m$ hypothetical approximations. It gives no bound for the threshold in Theorem~\ref{thm:A}. It
also gives no version of Ridout's theorem in its mixed form, in which only part of the denominator is $S$-smooth. For
the logarithm of an algebraic number $r$ of degree at least $2$, the arithmetic step would need a norm argument
\cite[\S8]{LJZ}; the case where a power $r^D$ is rational is covered by Theorem~\ref{thm:B} with $u=1/D$.

\subsection*{Exact checks}
Two steps of the proof are purely algebraic, and we checked them in exact arithmetic. The scripts are in the
ancillary folder \texttt{code/}.
\begin{itemize}
\item \texttt{row\_decomp\_check.py} (seed $1$; python-flint) builds matrices of the form of Section~\ref{sec:arith}
directly from the definition \eqref{eq:entry}, for $8$ small configurations with $r\in\{3/2,2/3,5/7,2,4/9,1/2\}$,
$b\in\{2,3,6,10\}$, $m\in\{1,2\}$, arbitrary integers $p_i$ and truncation orders $T_i\le5$. For simplicity the row,
column and label sets are boxes in the indices rather than the weighted sets of Section~\ref{sec:setup}; the
identities are the same. It verifies \eqref{eq:cleared} and \eqref{eq:rowdec} entry by entry, and that every
$c_{\rho,\lambda}$ is an integer. It then checks the divisibility of Lemma~\ref{lem:yu} on $300$ random nonsingular
square submatrices per configuration and for every threshold $A_0$. The divisibility holds in all cases. In $4$ of
the $8$ configurations some pair (submatrix, $A_0$) has $\kappa>0$, with $851$ such pairs in total; in one of them
($r=5/7$, $b=10$) the $b$-adic valuation of the determinant equals $\kappa$ for some pairs, so the bound is attained.
\item \texttt{params\_exact.py} (Python's \texttt{fractions} module) verifies every inequality of
Lemma~\ref{lem:params} in exact rational arithmetic, for the explicit choices of its proof, at
$\nu\in\{1.001,1.01,1.1,1.5,2,5\}$.
\end{itemize}
These checks test the identities used in the proof; the proof does not depend on them.

\section{Formal verification}\label{sec:lean}

Theorems~\ref{thm:A} and~\ref{thm:B} and Corollaries~\ref{cor:C} and~\ref{cor:D} have been formalised in Lean~4 with
Mathlib. The code is available at \url{https://github.com/telaviv/log-base-b-irrationality-exponent} (commit
\leancommit). For example, Theorem~\ref{thm:A} is formalised as
\begin{center}
\small
\begin{tabular}{l}
\texttt{theorem MuBLog.theoremA :~StatementA}, \quad where \texttt{StatementA} is\\[2pt]
$\forall$\,\texttt{r :~}$\QQ$\texttt{, 0 < r }$\to$\texttt{ r }$\ne$\texttt{ 1 }$\to$\ $\forall$\,\texttt{b :~}$\NN$%
\texttt{, 2 }$\le$\texttt{ b }$\to$\ $\forall$\,$\nu$\texttt{ :~}$\RR$\texttt{, 1 < }$\nu$\ $\to$\\
\texttt{\ \ \char`\{np :~}$\NN\times\ZZ$\texttt{ | |Real.log r - np.2 / b\char`\^np.1|}\\
\texttt{\ \ \ \ \ \ }$\le$\texttt{ b\char`\^(-(}$\nu$\texttt{ * np.1))\char`\}.Finite}
\end{tabular}
\end{center}
with the obvious casts to $\RR$. The statements are written with Mathlib's definitions (\texttt{Real.log},
\texttt{Irrational}, \texttt{Real.convergent}, \texttt{Nat.primeFactors}) and three short local definitions: the
exponent $\mu_b$ as a supremum, the digit $d_k=\lfloor b^kx\rfloor-b\lfloor b^{k-1}x\rfloor$ for $k\ge1$, and the
greatest prime factor. The formal digit function is shown to satisfy $0\le d_k<b$ and
$\sum_{k\ge1}d_kb^{-k}=x-\lfloor x\rfloor$. All final theorems depend only on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}, and there is no \texttt{sorry} in the development or in the code
it imports.

The formalisation is built on the Lean library \cite{RLog} for $\mu(\log r)=2$ (Apache License~2.0, commit
\texttt{f8f03e2}), which is itself built on the OpenAI library \cite{OAI}. The library is used unmodified. From it we
use the moving-centre interpolation theorem, the analytic upper bound, the parameter construction and the lemmas for
clearing denominators. Its proof of the $\mu=2$ arithmetic bound is not used; we replace it by the common-base bound
of Section~\ref{sec:arith}. Our own code, about $2700$ lines, is adapted throughout from Yu's Lean code for $\pi$
\cite{Yu} (Apache License~2.0), ported from Lean~\texttt{v4.36.0}: the divisibility lemma, the cleared rows and the
cleared minor, the parameter and comparison arguments, the covering lemma, and the convergent and digit arguments.
What we changed is the twist by $r^{jh}$ in the cleared rows and vectors (Lemma~\ref{lem:rowdec}), the interface to
the minor, interpolation theorem and analytic bound of \cite{RLog} in place of those of \cite{OAI}, and the
extension from $\log s$ to $u\log s+v$ and to linear combinations.

\subsection*{The interpolation theorem}
Theorem~\ref{thm:interp}, with the same map, the same hypotheses \eqref{eq:interp-hyp} and the same order of choices,
is the theorem \lean{OAI.PiExponent.DistinctMultiplicative.separated_distinct_multiplicative_interpolation} of
\cite{RLog}. (There the integer $R$ is chosen after $m$ and $K$ as well as the weights, which is harmless since $m$
and $K$ are fixed first; this is why Theorem~\ref{thm:interp} says that $R$ depends on $m$, $K$, $W$ and $V$.) We
checked that it depends only on the three standard axioms. The formal proof of Theorem~\ref{thm:A} calls the lemma
\lean{OAI.PiExponent.DistinctMultiplicative.Degree.Weighted.eventual_interpolation_of_separated_weights} of
\cite{RLog}, from which that theorem is derived. This lemma replaces the unspecified thresholds by explicit
separation conditions on the weights and a volume condition $K(1+3\sigma)^{m+1}w_0\theta^m/v_0<1$ for a parameter
$\sigma>0$. So the interpolation theorem is part of the kernel-checked proof, and Theorem~\ref{thm:A} does not depend
on the proof in \cite{LJZ}.

\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.68\textwidth}}
\toprule
Here & Lean (namespace \texttt{MuBLog} unless a source is given)\\
\midrule
Theorem~\ref{thm:interp} & \lean{OAI.PiExponent.DistinctMultiplicative.separated_distinct_multiplicative_interpolation}
\cite{RLog}; the proof calls \lean{Degree.Weighted.eventual_interpolation_of_separated_weights} there\\
Lemma~\ref{lem:trunc} & \lean{Param.cofinal_packets} (interpolation at the centres $(r^j,jp_i/q_i)$), with the
truncation and the nonzero minor from
\lean{IrrationalityReview.RationalLogMatrixBridge.rationalBase_nonzero_centeredSelectedMinor} \cite{RLog}\\
\eqref{eq:cleared}, Lemma~\ref{lem:rowdec} & \lean{Arith.cleared_entry_expansion},
\lean{Arith.clearedMatrix_row_decomposition}\\
Lemma~\ref{lem:yu} & \lean{Yu.Determinant.row_decomposition_dvd_det}\\
Proposition~\ref{prop:arith} & \lean{Arith.arith}\\
Proposition~\ref{prop:analytic} & \lean{RationalLogReview.Analytic.actual_minor_analytic_bound} \cite{RLog}\\
Section~\ref{sec:proof} & \lean{Param.no_muData}, \lean{Param.log_power_bound_of_arith}\\
Theorem~\ref{thm:A} & \lean{theoremA}, \lean{theoremA_exponent}\\
Lemma~\ref{lem:cover} & \lean{Cor.covering}\\
Theorem~\ref{thm:B} & \lean{theoremB}, \lean{theoremB_irrational}, \lean{theoremB_exponent}, \lean{theoremB_linear},
\lean{theoremB_linear_reduction}\\
Corollary~\ref{cor:C} & \lean{corollaryC}, \lean{corollaryC_convergents}\\
Corollary~\ref{cor:D} & \lean{corollaryD_runs}, \lean{corollaryD_changes}, \lean{corollaryD_other},
\lean{corollaryD_binary}\\
\bottomrule
\end{tabular}
\end{center}

The formal proof differs from the text in the following points. None of them changes a statement of
Section~\ref{sec:intro}.
\begin{itemize}
\item \emph{Parameters.} Instead of Lemma~\ref{lem:params} and the choices of Section~\ref{sec:proof}, the formal proof
takes the parameters of \cite{RLog} at the exponent $\nu+1$, as Yu's Lean code does for $\pi$. The gap of the $\mu=2$
argument at $\nu+1$, namely $(\nu+1)(A(1-\eta)-\theta)-(1-\theta)$, equals the gap $g$ of \eqref{eq:gap}. The label bound
\eqref{eq:labelcap} is derived from the condition that the collision rate exceeds $1$, not from the separate condition
$2(m+1)KA^m<\eta/2$.
\item \emph{Denominator.} The clearing factor is $\prod_i\operatorname{lcm}(1,\dots,T_i)^{\lfloor H/w_i\rfloor}$, that of
\cite{RLog}, instead of $D_H$. This adds $\Lambda\sum_i1/w_i$ to $\Ear$, which tends to $0$ with $w_*$.
\item \emph{Analytic constants.} The radius and the error terms are those of \cite{RLog} (for instance the radius
$(4(|\log r|+1)+1)K$ and $\log(2K)$ in place of $\log K$), not those of Proposition~\ref{prop:analytic}. Only their
limits matter.
\item \emph{Form of Theorem~\ref{thm:A}.} It is first proved in the form ``for all large $n$ and all $p$,
$|\log r-p/b^n|>b^{-n\nu}$'', then converted into the finiteness and exponent forms.
\item \emph{Theorem~\ref{thm:B}.} The passage from $\log s$ to $u\log s+v$ is done by an affine transfer of the smooth
bound, equivalent to Step~2 of the proof.
\item \emph{Slight strengthenings.} In the formal Theorem~\ref{thm:B} the set $S$ is any finite set of natural numbers,
and the formal Corollary~\ref{cor:D} allows every integer $d$.
\end{itemize}
The following are not formalised: the expression of $\mu_b(x)$ by a limsup in Section~\ref{sec:intro} (the formal
$\mu_b$ is the supremum); the base-$2$ sentence of Corollary~\ref{cor:D}(b) for general $x=u\log s+v$, which is
formalised for $x=\log s$ (\lean{corollaryD_binary}) and otherwise follows at once from \lean{corollaryD_other} and
$0\le d_k<b$; the proof of Theorem~\ref{thm:interp} given in \cite{LJZ} (the formal proof is that of \cite{RLog}); and
the remarks and exact checks of Section~\ref{sec:remarks}.

An independent check of the formal statements against those of this paper found two minor gaps (the rational shift
$v$ for linear combinations, and the base-$2$ statement for $\log s$ other than $\log2$); both were fixed, and the
revised statements were not checked again. The formal proof has not been replayed in an independent kernel. Lean and
Mathlib are at Lean version \texttt{v4.34.1} and Mathlib commit \texttt{d13f23b}.

\subsection*{Acknowledgements}
The proof, the computations, the formalisation and the text were produced with the help of Claude (Anthropic), an AI
system. Independent AI review passes checked the argument and the text, and an independent AI check compared the
formal statements with this paper. Any errors are the author's responsibility.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}